\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\AC}{\mathsf{AC}}
\newcommand{\ACo}{\mathsf{AC}_{\mathrm{WO}}}
\newcommand{\PP}{\mathsf{PP}}
\newcommand{\FB}{\mathsf{FB}}
\newcommand{\FBwit}{\mathsf{FB}_{\mathrm{wit}}}
\newcommand{\SVC}{\mathsf{SVC}}
\newcommand{\WO}{\mathrm{WO}}
\newcommand{\inj}{\preccurlyeq}
\newcommand{\eqp}{\simeq}
\newcommand{\pw}{\mathcal{P}}
\newcommand{\Ha}{\mathsf{H}}
\newcommand{\Min}{\mathsf{M}}
\newcommand{\Bound}{\mathsf{B}}
\newcommand{\NF}{\mathsf{N}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\scard}{\operatorname{sc}}
\newcommand{\cle}{\leq_{\mathrm{c}}}

\begin{document}
\raggedbottom

\title[Reverse consequences of a cardinal normal form in ZF]{Reverse consequences of a fixed cardinal normal form in ZF}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
Work in Zermelo--Fraenkel set theory without assuming Choice. Suppose one fixed non-well-orderable set $A$ suffices to write each set $X$ up to bijection as $\alpha\sqcup(\beta\times A)$ for ordinals $\alpha,\beta$. The witnesses may vary with $X$. We recover choice for all ordinal-indexed families and the Partition Principle. Every non-well-orderable set contains a copy of $A$, and every non-well-orderable surjective image of $A$ is equipotent to $A$. Writing $w(X)$ for the largest well-ordered cardinal injecting into $X$, we obtain $w(A)\times A\cong A\cong A^2$. Two cardinal coordinates determine the injection order and the interval of possible maximal-antichain sizes extending any nonempty antichain. We prove $Y^X\cong Y^{w(X)}$ for every $Y$. Moreover, $Y^X$ injects into $Y^Z$ for every nonempty $Y$ exactly when $w(X)\le w(Z)$. These are internal implications. We make no model-existence claim.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In Zermelo--Fraenkel set theory ($\ZF$), two sets can be incomparable by injection if the Axiom of Choice ($\AC$) fails. How much choice would we recover if just one non-well-orderable set, together with the ordinals, sufficed to represent every cardinal?

One starting point is Blass's principle of small violations of choice, which holds in symmetric extensions of models of $\ZF+\AC$ \cite[Theorem~4.3]{Blass1979}, as recalled in \cite[Introduction]{RyanSmith2025}. It gives presentations using one fixed set. In work on the Partition Principle ($\PP$) \cite{OpenAIPartition2026} and finite cardinal bases \cite{CancadoReport2026,CancadoNote2026}, surjective presentations over a fixed set $A$, choice for ordinal-indexed families and a classification of the non-well-orderable images of $A$ lead to an actual product normal form. We investigate the converse.

We work in classical first-order $\ZF$. Write $X\inj Y$ for the existence of an injection $X\hookrightarrow Y$, $X\eqp Y$ (or $X\cong Y$) for equipotence, and $X\prec Y$ for $X\inj Y$ and $Y\not\inj X$. Write $\WO(X)$ if $X$ admits a well-ordering, abbreviating well-orderable to WO.

For a WO set $X$, $|X|$ denotes its initial ordinal. Write $\kappa^+$ for the \emph{successor cardinal} of an initial ordinal $\kappa$, including $n^+=n+1$ for finite $n$. For arbitrary $X$ let $\scard(X)$ be its Scott cardinal, the set of all sets equipotent to $X$ of least possible rank \cite[Section~11.2]{Jech1973}, as in \cite[Introduction]{BlassKulshreshtha2026}. Define
\[
\scard(X)\cle\scard(Y)\quad\Longleftrightarrow\quad X\inj Y .
\]
Bijections between representatives show that this order is well defined. Comparing the sets of representatives themselves by injection would be a different operation. References to classes below abbreviate formulas of $\ZF$.

Tagged unions are $X\sqcup Y=(\{0\}\times X)\cup(\{1\}\times Y)$ and $\bigsqcup_{i\in I}X_i=\{(i,x):i\in I,\ x\in X_i\}$. We identify each summand with its tagged copy when speaking of inclusion. Write $Y^X$ for the set of functions $X\to Y$, identifying functions on a finite ordinal with tuples. Thus $Y^\varnothing=\{\varnothing\}$ (including $0^0=1$) and $\varnothing^X=\varnothing$ for $X\neq\varnothing$. In numerical inequalities $2^n$ for finite $n$ denotes the number of binary $n$-tuples.

By Hartogs' theorem \cite{Hartogs1915}, every set $X$ has a Hartogs ordinal
\[
h(X)=\min\{\xi\in\Ord:\xi\not\inj X\}.
\]
Indeed, the order types of well-orderings of subsets of $X$ form a set by Replacement. This set is downward closed and consists exactly of the ordinals injecting into $X$. It is therefore the ordinal $h(X)$ itself. A bijection onto a smaller ordinal would give an injection into $X$, so $h(X)$ is an initial ordinal.

\begin{definition}[Choice fragments and parameter assertions]\label{def:principles}
Let $\ACo$ assert that for every ordinal $\delta$ and every family $(E_i)_{i<\delta}$ of nonempty sets of arbitrary rank, the product $\prod_{i<\delta}E_i$ is nonempty. Let $\PP$ assert that whenever $X$ surjects onto $Y$, there is an injection $Y\hookrightarrow X$. This injection need not be a section. We also count the empty set below every set in the reverse-surjection comparison.

Fix a nonempty set $A$. Define the following internal assertions with parameter $A$:
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item $\SVC(A)$: for every nonempty set $X$ there exist $\eta\in\Ord$ and a surjection $\eta\times A\twoheadrightarrow X$ (equivalently $A\times\eta\twoheadrightarrow X$).
\item $\SVC^+(A)$: for every set $X$ there exist $\eta\in\Ord$ and an injection $X\hookrightarrow\eta\times A$.
\item $\Ha(A)$: the conjunction of $\SVC(A)$, $\ACo$, and the homogeneous-image condition that every non-WO set $B$ admitting a surjection $A\twoheadrightarrow B$ satisfies $B\eqp A$.
\item $\NF(A)$: the fixed-parameter product normal form
\begin{equation}\label{eq:nf}
\forall X\ \exists\alpha,\beta\in\Ord\ \exists f\ \bigl(f:X\xrightarrow{\sim}\alpha\sqcup(\beta\times A)\bigr).
\end{equation}
\item $\Bound(A)$: the simultaneous single-ordinal two-sided bound
\begin{equation}\label{eq:bound}
\forall X\ \exists\theta\in\Ord\quad \theta\inj X\inj\theta\times A.
\end{equation}
\item $\Min(A)$: every non-WO subset $B\subseteq A$ satisfies $B\eqp A$.
\end{enumerate}
\end{definition}

\begin{remark}[Quantifier order and absence of class choice]\label{rem:quantifiers}
In \eqref{eq:nf}, one fixed set $A$ serves every set $X$, and $\beta\times A$ is an actual Cartesian product. Given an ordinal-indexed partition with pieces individually equipotent to $A$, assembling a product bijection respecting those pieces requires a family of bijections. Here $\NF(A)$ asserts only the separate existence of $\alpha,\beta$ and $f$ for each individual set $X$. No simultaneous class-sized selector $X\mapsto(\alpha_X,\beta_X,f_X)$ is assumed. When $A$ is required to be non-WO, the combined hypothesis of Sections~\ref{sec:order}--\ref{sec:sections} is the single first-order sentence
\begin{equation}\label{eq:psi}
\exists A\,\Bigl[\neg\WO(A)\land \forall X\,\exists\alpha,\beta\in\Ord\,\exists f\,\bigl(f:X\xrightarrow{\sim}\alpha\sqcup(\beta\times A)\bigr)\Bigr],
\end{equation}
instantiated at a fixed witness $A$. In \eqref{eq:bound}, the lower and upper bounds must use the \emph{same} ordinal $\theta$; replacing $\theta$ by two unrelated ordinals loses the Hartogs-ceiling obstruction in Section~\ref{sec:ordinal-choice} (since $0\inj X\inj\eta\times A$ reduces to $\SVC^+(A)$ alone).
\end{remark}

We first characterize the normal form. Under $\ACo$, every set $X$ possesses a largest WO cardinal $w(X)$ injecting into $X$ (verified at the beginning of Section~\ref{sec:absorption}).

\begin{theorem}[Equivalence and internal absorption]\label{thm:main}
In $\ZF$, for every nonempty set $A$, the following four assertions are pairwise equivalent:
\[
\Ha(A)\ \Longleftrightarrow\ \NF(A)\ \Longleftrightarrow\ \bigl(\Bound(A)\land\Min(A)\bigr)\ \Longleftrightarrow\ \bigl(\SVC^+(A)\land\ACo\land\Min(A)\bigr).
\]
When $\WO(A)$ holds, each of these assertions is equivalent to $\AC$. When $\neg\WO(A)$ holds under these equivalent assertions, $A$ has the least non-WO cardinality (every non-WO set $X$ satisfies $A\inj X$), $\PP$ holds, and with $\mu=w(A)$ one has $\aleph_0\le\mu$ and
\[
\mu\times A\eqp A\eqp A^2.
\]
\end{theorem}

The forward derivation $\Ha(A)\Rightarrow\NF(A)$ and the resulting finite cardinal basis property already appear in Can\c{c}ado \cite[Section~2, Definition~2.2, Theorem~2.3, Lemmas~2.4--2.5, and Corollary~2.7]{CancadoReport2026} (and \cite[Sections~2--4]{CancadoNote2026}), adapting the presentation slicing of OpenAI \cite[Lemma~7.1]{OpenAIPartition2026} and Ryan-Smith \cite[Propositions~3.17 and~3.20]{RyanSmith2025}.

Can\c{c}ado's supporting blueprint \cite[Section~3, lines~54--62]{CancadoSupplement2026} also gives an injective sufficient condition for a finite sum of generators. Intersect the image of an embedding into ordinally many copies of the sum with each slice, classify the resulting subsets and apply ordinal choice. For one generator this already proves $\SVC^+(A)\land\ACo\land\Min(A)\Rightarrow\NF(A)$. The supplement distinguishes classification of subsets from classification of arbitrary images and draws no conclusion about $\PP$ for the finite list. We recover image homogeneity and $\PP$ in the one-generator case.

The argument has three parts.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item \emph{Recovery of ordinal choice and surjective-image homogeneity.} In Section~\ref{sec:ordinal-choice}, Lemma~\ref{lem:bound} shows that the two-sided bound $\Bound(A)$ is equivalent to $\SVC^+(A)\land\ACo$ by excluding large limit Hartogs numbers and applying Ryan-Smith's upward transfer \cite[Definition~3.2, Proposition~3.3, and Theorem~3.4]{RyanSmith2024}; Proposition~\ref{prop:finite-list} extends $\ACo$ recovery to any finite-generator product normal form (compare \cite[Section~6]{CancadoNote2026}). In Section~\ref{sec:absorption}, Lemma~\ref{lem:square} proves $\mu\times A\eqp A\eqp A^2$ from $\ACo$, $\Min(A)$, $\neg\WO(A)$, and a single embedding $A^2\hookrightarrow\eta\times A$ by slicing $A^2$ twice without forcing, monoid actions, or ground cardinal preservation. That absorption upgrades $\SVC^+(A)\land\ACo\land\Min(A)$ to full surjective-image homogeneity $\Ha(A)$ and hence $\PP$ (Proposition~\ref{prop:pp}).
\item \emph{Internal cardinal order and prescribed-antichain extension intervals.} For the concrete symmetric model of \cite{OpenAIPartition2026}, Can\c{c}ado \cite[Sections~3.1--3.2, equations~(1)--(5)]{CancadoReport2026} derived absorption via a monoid action and computed the two-coordinate cardinal order and squares. Lemma~\ref{lem:square} makes the two-coordinate order isomorphism (Theorem~\ref{thm:order}), Can\c{c}ado's finite-basis theorem and the 24 well-foundedness variants of Blass and Kulshreshtha \cite[Definition~4.1 and Proposition~9.8]{BlassKulshreshtha2026} (Corollary~\ref{cor:fb}), and the square formula $X^2\eqp w(X)\times A$ (Proposition~\ref{prop:squares}) purely internal consequences of $\NF(A)$ in Section~\ref{sec:order}. Section~\ref{sec:antichains} then determines the exact closed integer interval of finite maximal-antichain sizes extending any prescribed nonempty antichain (Theorem~\ref{thm:gap} and Example~\ref{ex:antichain-sizes}), comparing Feldman and Orhon \cite[Theorem~1 and pp.~6--7]{FeldmanOrhon2008} and Kach's spectrum question \cite{Kach2011}.
\item \emph{Internal exponent collapse, all-base comparison, and witness-selection boundaries.} Can\c{c}ado \cite[Section~3.3, equations~(7)--(10)]{CancadoReport2026} proved $Y^X\eqp Y^{w(X)}$ in the concrete symmetric model using supported names, and compared all-base cancellation with a $\ZF+\AC$ singular-base separation in \cite[Section~3.7]{CancadoReport2026}. In Section~\ref{sec:exponents}, we isolate the separating-coordinate identity $w(Y^X)=w(w(Y)^{w(X)})$ (Lemma~\ref{lem:sep}) and prove in $\ZF+\ACo$ alone that $w(X)\le w(Z)$ holds if and only if $w(b^X)\le w(b^Z)$ for every WO cardinal $b\ge 1$ (Proposition~\ref{prop:aco-compare}), combining an explicit finite base-$2$ test with a singular-base diagonal recursion that never well-orders $b^\lambda$. Together with $A\inj\pw(\mu)$ (Lemma~\ref{lem:power}), this yields an internal proof of $Y^X\eqp Y^{w(X)}$ for all sets $X,Y$ and the equivalence $(\forall Y\neq\varnothing,\ Y^X\inj Y^Z)\iff w(X)\le w(Z)$ under $\Ha(A)$ with $\neg\WO(A)$ (Theorem~\ref{thm:profile}). Finally, Section~\ref{sec:sections} starts from the selector obstruction of OpenAI \cite[Lemma~7.4]{OpenAIPartition2026} to prove that Choice holds for all $I$-indexed families if and only if $\WO(I)$, constructs an abstract surjection $A\twoheadrightarrow A$ with all fibers equipotent to $A$ and no section (Proposition~\ref{prop:choice}), and characterizes witness-assigned finite bases over $\ZF$ (Proposition~\ref{prop:assigned-bases}).
\end{enumerate}

\begin{remark}[Scope boundary on model existence and consistency]\label{rem:no-consistency}
The results are implications in $\ZF$ or, where specified, in $\ZF+\ACo$. We prove neither the existence of a model of \eqref{eq:psi} nor its consistency relative to $\ZF$. OpenAI \cite[Propositions~3.6--3.8, Theorem~6.3 and proof of Theorem~7.5]{OpenAIPartition2026} uses the same label set for the three clauses of $\Ha(A)$ in a proposed symmetric model. Its displayed forcing assertion~(8.1) lists $\PP$, $\neg\AC$ and $\ACo$. The syntactic Lean target adds precisely those sentences to $\ZF$ (Section~\ref{subsec:formal-scope}). Neither display includes \eqref{eq:psi}. A transfer by that route would require checking the additional fixed sentence over all internal names, the supported quotient witnesses below strengthenings, the truth lemma for standard formulas and all $\ZF$ schema instances. We draw no conclusion about finite bases from $\PP$ alone and make no claim of priority.
\end{remark}

\section{Methodology}\label{sec:methods}

Fereydoun Memarzanjany directed the research, selected the problems and scope, set the attribution and verification standards and completed editorial review of the project. This account makes no assertion of human mathematical verification of the proofs or citations.

The following AI tools contributed to the research and exposition.
\begin{itemize}[leftmargin=2em]
\item \emph{Exploration and proofs.} OpenAI Astra was used for preliminary notes on $\Ha(A)$ and symmetric-model arithmetic (31 December 2026). OpenAI Codex (GPT-6.3 Astra, 1 January 2027) identified Can\c{c}ado's 7 October 2026 reports \cite{CancadoReport2026,CancadoNote2026}, developed the reverse implications, double-slicing argument, antichain intervals, exponent comparison and witness-selection results, and wrote the initial Python tests.
\item \emph{Earlier audit.} A separate GPT-6.3 Astra session checked the precursor proofs and finite examples. It identified the overlap with Can\c{c}ado's supplement \cite[Section~3, lines~54--62]{CancadoSupplement2026}, called for separate treatment of the finite test and ordinal-choice comparison, and traced the selector obstruction to \cite[Lemma~7.4]{OpenAIPartition2026}.
\item \emph{Drafting and revision.} Google Gemini~4 Carbon (high reasoning effort, 2 January 2027) rewrote the precursor, expanded proofs and references, incorporated these credits, omitted a conditional consistency argument, and extended and ran the finite tests. OpenAI Codex (GPT-6.3 Astra, maximum reasoning effort, 2 January 2027) reviewed that draft, checked the source correspondences, corrected the cardinal and ordinal comparisons, tagged constructions and formalization account, checked the finite examples independently, and prepared and rebuilt this revision.
\end{itemize}

The proofs are given in the text. Section~\ref{subsec:formal-scope} describes the scope of the external Lean material. Section~\ref{subsec:finite-controls} specifies the finite tests. The scripts and logs are retained separately from the manuscript and are unnecessary for any deduction.

\section{Recovering ordinal choice from two-sided bounds}\label{sec:ordinal-choice}

We recall why $\lambda\times\lambda\eqp\lambda$ for each infinite initial ordinal $\lambda$ in $\ZF$. If there is a counterexample, take the least one. Order $\lambda\times\lambda$ by maximum coordinate first and then lexicographically. This well-orders the product. At $(\xi,\eta)$ the predecessors lie in $\delta\times\delta$, where $\delta=\max(\xi,\eta)+1<\lambda$ because $\lambda$ is a limit ordinal. If $\delta$ is finite its square is finite. If $\delta$ is infinite its square has size $|\delta|<\lambda$ by minimality. Thus every proper initial segment has size less than $\lambda$. An order type greater than $\lambda$ would have an initial segment of order type $\lambda$. Hence the order type is at most $\lambda$, and the diagonal gives the reverse injection.

\begin{lemma}[Two-sided bound characterization]\label{lem:bound}
In $\ZF$, for every nonempty set $A$,
\[
\Bound(A)\quad\Longleftrightarrow\quad \SVC^+(A)\land\ACo.
\]
\end{lemma}

\begin{proof}
Assume $\SVC^+(A)\land\ACo$, and let $X$ be any set. Fix an ordinal $\eta$ and an injection $e:X\hookrightarrow\eta\times A$. Let $O=\{i<\eta:e[X]\cap(\{i\}\times A)\neq\varnothing\}\subseteq\eta$ be the set of occupied first coordinates. As a set of ordinals, $O$ admits a unique order isomorphism $\pi:\theta\xrightarrow{\sim} O$ from an ordinal $\theta$ (with $\theta=0$ when $X=\varnothing$). By $\ACo$ applied to the $\theta$-indexed family of nonempty preimages $F_\xi=\{x\in X:e(x)\in\{\pi(\xi)\}\times A\}$ ($\xi<\theta$), there is an injection $\theta\hookrightarrow X$, while $(\pi^{-1}\times\mathrm{id}_A)\circ e$ injects $X$ into $\theta\times A$. Thus $\Bound(A)$ holds.

Conversely, assume $\Bound(A)$. Then $\SVC^+(A)$ is immediate. Put $\chi=\max(\aleph_0,h(A))$, an infinite initial ordinal. We first check in $\ZF$ that for every set $X$, the Hartogs ordinal $h(X)$ cannot be a limit cardinal $\lambda>\chi$. Suppose toward a contradiction that $h(X)=\lambda$ is a limit cardinal above $\chi$, and fix $\theta\in\Ord$ with $\theta\inj X\inj\theta\times A$. Because $\theta\inj X$, we have $\theta<h(X)=\lambda$. Fix an injection $e:X\hookrightarrow\theta\times A$. For any WO subset $W\subseteq X$, fix a well-ordering $<_W$ of $W$ and let $\rho:W\to A$ send $w\in W$ to the second coordinate of $e(w)$. Its image $B=\rho[W]\subseteq A$ is well-ordered without any auxiliary choice by comparing elements $b\in B$ via their $<_W$-least preimages $\min_{<_W}(\rho^{-1}[\{b\}])$. Hence there is a bijection $\psi:B\xrightarrow{\sim}\zeta$ onto an ordinal $\zeta<h(A)\le\chi$. Because $e$ is injective on $W$, the map $w\mapsto(\pi_1(e(w)),\psi(\rho(w)))$ injects $W$ into $\theta\times\zeta\subseteq\theta\times\chi$. Letting $\kappa=\max(|\theta|,\chi)$, we have $\theta\times\chi\inj\kappa\times\kappa\eqp\kappa$ since $\kappa\ge\chi\ge\aleph_0$, and therefore $|W|\le\kappa$ for every WO subset $W\subseteq X$. Consequently $\kappa^+\not\inj X$, so $h(X)\le\kappa^+$. Because $\lambda>\chi$ is a limit cardinal and $|\theta|<\lambda$, we have $\kappa<\lambda$ and thus $\kappa^+<\lambda$, contradicting $h(X)=\lambda$.

To deduce $\ACo$, we adapt the upward-transfer construction of Ryan-Smith \cite[Definition~3.2, Proposition~3.3, and Theorem~3.4]{RyanSmith2024}, which requires only an eventual obstruction to limit Hartogs numbers. Suppose $\ACo$ failed, and let $\delta\in\Ord$ be the least ordinal admitting a family $(E_i)_{i<\delta}$ of nonempty sets with $\prod_{i<\delta}E_i=\varnothing$. Note that $\delta$ cannot be $0$ (as $\prod_{i<0}E_i=\{\varnothing\}$) and cannot be a successor ordinal $\gamma+1$ (by minimality of $\delta$ there exists $t\in\prod_{i<\gamma}E_i$, and fixing a single element $e\in E_\gamma$ yields $t\cup\{(\gamma,e)\}\in\prod_{i<\gamma+1}E_i$). Thus $\delta$ is a nonzero limit ordinal, and $T_i=\prod_{j<i}E_j$ is nonempty for every $i<\delta$. By transfinite recursion on $i<\delta$, define
\[
D_{<i}=\bigsqcup_{j<i}D_j,\qquad \lambda_i=\max\{\chi,h(D_{<i})\}^+,\qquad D_i=T_i\times\lambda_i.
\]
For $j<i<\delta$, fixing a single element $t_0\in T_j$ embeds $\lambda_j\hookrightarrow D_j\hookrightarrow D_{<i}$ via $\xi\mapsto(j,(t_0,\xi))$, so $\lambda_j<h(D_{<i})<\lambda_i$. Hence $(\lambda_i)_{i<\delta}$ is a strictly increasing sequence of successor cardinals above $\chi$ indexed by the nonzero limit ordinal $\delta$, and $\lambda=\sup_{i<\delta}\lambda_i>\chi$ is a limit cardinal. Put $D=\bigsqcup_{i<\delta}D_i$. Every ordinal $\xi<\lambda$ satisfies $\xi<\lambda_i$ for some $i<\delta$ and therefore injects into $D_i$ and then into $D$ by tagging with $i$, giving $h(D)\ge\lambda$. If there existed an injection $g:\lambda\hookrightarrow D$, its range $g[\lambda]$ could not be contained in any $D_{<i}$ ($i<\delta$), because $\lambda>\lambda_i>h(D_{<i})$. Hence for every $j<\delta$ there would exist an ordinal $\xi<\lambda$ such that $g(\xi)\in\{i\}\times D_i$ for some $i>j$ (apply the bound to $D_{<j+1}$). Letting $\xi(j)<\lambda$ be the least such ordinal and writing $g(\xi(j))=(i_j,(t_j,\gamma_j))$ with $i_j>j$ and $t_j\in T_{i_j}=\prod_{k<i_j}E_k$, setting $c(j)=t_j(j)\in E_j$ defines a choice function $c\in\prod_{j<\delta}E_j$ without making any simultaneous choices across $(T_i)_{i<\delta}$. This contradicts $\prod_{j<\delta}E_j=\varnothing$. Thus $\lambda\not\inj D$, so $h(D)=\lambda$ is a limit cardinal strictly above $\chi$, contradicting the ceiling established in the previous paragraph. Therefore $\ACo$ holds.
\end{proof}

\begin{proof}[Proof of $\Ha(A)\Rightarrow\NF(A)\Rightarrow\Bound(A)\land\Min(A)$ in Theorem~\ref{thm:main}]
First assume $\Ha(A)$ and let $X$ be any set, following Can\c{c}ado \cite[Lemma~2.4]{CancadoReport2026}. If $X=\varnothing$, take $\alpha=\beta=0$. If $X\neq\varnothing$, use $\SVC(A)$ (after exchanging factors) to fix an ordinal $\eta$ and a surjection $s:\eta\times A\twoheadrightarrow X$. For each $i<\eta$, set
\[
B_i=s[\{i\}\times A],\qquad T_i=B_i\setminus\bigcup_{j<i}B_j.
\]
The $T_i$ are pairwise disjoint and cover $X$. Whenever $T_i\neq\varnothing$, fixing one element $t_0\in T_i$ and mapping $a\in A$ to $s(i,a)$ if $s(i,a)\in T_i$ and to $t_0$ otherwise exhibits $T_i$ as a surjective image of $A$ (this proves existence of a surjection for one slice $T_i$ at a time and chooses no family of defaults). Let $I=\{i<\eta:\neg\WO(T_i)\}\subseteq\eta$. For $i\in I$, the homogeneous-image clause of $\Ha(A)$ guarantees that the set of bijections $\{f\in T_i^A:f\text{ is bijective}\}$ is nonempty; for $i\in\eta\setminus I$, the set of well-orderings $\{R\subseteq T_i\times T_i:R\text{ well-orders }T_i\}$ is nonempty (containing $\varnothing$ when $T_i=\varnothing$). Applying $\ACo$ across $i<\eta$ selects one bijection $f_i:A\xrightarrow{\sim}T_i$ for each $i\in I$ and one well-ordering $<_i$ of $T_i$ for each $i\in\eta\setminus I$. Ordering $\bigcup_{i\in\eta\setminus I}T_i$ first by slice index $i$ and then by $<_i$ inside $T_i$ gives a bijection with an ordinal $\alpha$, while reindexing $I$ by its order type $\beta\in\Ord$ combines $(f_i)_{i\in I}$ into a bijection $\beta\times A\xrightarrow{\sim}\bigcup_{i\in I}T_i$. Thus $X\eqp\alpha\sqcup(\beta\times A)$, proving $\NF(A)$.

Next assume $\NF(A)$. Fix one element $a_0\in A$. For any set $X$, fix $\alpha,\beta\in\Ord$ and a bijection $X\xrightarrow{\sim}\alpha\sqcup(\beta\times A)$, and choose an ordinal $\theta$ equipotent to $\alpha\sqcup\beta$ (for example $\theta=\beta+\alpha$). Sending $\alpha$ identically and $i<\beta$ to $(i,a_0)$ embeds $\alpha\sqcup\beta$ into $\alpha\sqcup(\beta\times A)$, while sending $i<\alpha$ to $((0,i),a_0)$ and $(j,a)\in\beta\times A$ to $((1,j),a)$ embeds $\alpha\sqcup(\beta\times A)$ into $(\alpha\sqcup\beta)\times A$. Reindexing by $\theta\eqp\alpha\sqcup\beta$ yields $\theta\inj X\inj\theta\times A$, so $\Bound(A)$ holds. Moreover, for any non-WO set $X$, its normal form $X\eqp\alpha\sqcup(\beta\times A)$ must have $\beta>0$, so $A\eqp\{0\}\times A\hookrightarrow\beta\times A\hookrightarrow X$. When $A$ is non-WO, it therefore has the least non-WO cardinality. In particular, every non-WO subset $B\subseteq A$ satisfies $A\inj B\inj A$, whence $B\eqp A$ by the Cantor--Bernstein theorem in $\ZF$. This proves $\Min(A)$.
\end{proof}

We next apply Lemma~\ref{lem:bound} to the finite list of generators considered by Can\c{c}ado in \cite[Section~6]{CancadoNote2026} and \cite[Sections~1--3]{CancadoSupplement2026}.

\begin{proposition}[Ordinal choice from a finite list of generators]\label{prop:finite-list}
In $\ZF$, let $0<d<\omega$ and let $A_0,\dots,A_{d-1}$ be fixed nonempty sets. Suppose that for every set $X$ there exist ordinals $\alpha_0,\dots,\alpha_{d-1}$ such that
\[
X\eqp\bigsqcup_{j<d}(\alpha_j\times A_j).
\]
Then $\Bound(A)$ holds for $A=\bigsqcup_{j<d}A_j$, and consequently $\ACo$ holds.
\end{proposition}

\begin{proof}
By finite induction on $d$ in $\ZF$, fix an element $a_j\in A_j$ for each $j<d$. Given $X\eqp\bigsqcup_{j<d}(\alpha_j\times A_j)$, let $\theta\in\Ord$ be the order type of the lexicographically well-ordered disjoint union $\bigsqcup_{j<d}\alpha_j$. Mapping $(j,\xi)\in\bigsqcup_{j<d}\alpha_j$ to $(j,(\xi,a_j))$ injects $\theta$ into $X$, while the coordinate inclusions $A_j\hookrightarrow\bigsqcup_{k<d}A_k=A$ inject $\bigsqcup_{j<d}(\alpha_j\times A_j)$ into $\bigsqcup_{j<d}(\alpha_j\times A)\eqp\theta\times A$. Lemma~\ref{lem:bound} then implies $\ACo$. This argument gives a bound on the disjoint sum. It uses no classification of its non-WO subsets.
\end{proof}

\section{Internal absorption, homogeneous images, and the Partition Principle}\label{sec:absorption}

Under $\ACo$ every set $X$ possesses a largest WO cardinal $w(X)$ injecting into $X$, and $h(X)=w(X)^+$ (compare \cite[Theorem~3.4]{RyanSmith2024}). Indeed, apply $\ACo$ to the sets of injections $\xi\hookrightarrow X$ for $\xi<h(X)$ to obtain a family $(u_\xi)_{\xi<h(X)}$. The union $W=\bigcup_{\xi<h(X)}u_\xi[\xi]$ is the image of the lexicographically well-ordered set $\bigsqcup_{\xi<h(X)}\xi$ under $(\xi,\gamma)\mapsto u_\xi(\gamma)$. Least preimages well-order $W$. Thus $|W|<h(X)$ and $|\xi|\le |W|$ for every ordinal $\xi<h(X)$. In particular every initial ordinal below $h(X)$ is at most $|W|$. Since $h(X)$ itself is initial, $h(X)=|W|^+$, and $w(X)=|W|$ as claimed. This includes $X=\varnothing$. Similarly, any WO-indexed union of WO sets is WO under $\ACo$. Choose a well-ordering on each piece and take least preimages under the projection of their ordered disjoint union.

\begin{lemma}[Double-slicing absorption]\label{lem:square}
In $\ZF$, assume $\ACo$, $\Min(A)$, and $\neg\WO(A)$. If $A^2\inj\eta\times A$ for some ordinal $\eta$, then with $\mu=w(A)$ one has $\aleph_0\le\mu$ and
\[
\mu\times A\eqp A\eqp A^2.
\]
\end{lemma}

\begin{proof}
Since $A$ is non-WO it is infinite. Every finite ordinal injects into $A$ by induction, extending each finite list by a point outside its range. The largest WO cardinal $\mu$ injecting into $A$ therefore dominates every finite cardinal, so $\mu\ge\aleph_0$.

Fix an injection $g:A^2\hookrightarrow\eta\times A$. For each $a\in A$, consider the row image $g[\{a\}\times A]\subseteq\eta\times A$. Its intersections with the columns $\{i\}\times A$ ($i<\eta$) cannot all be WO: otherwise $g[\{a\}\times A]=\bigcup_{i<\eta}\bigl(g[\{a\}\times A]\cap(\{i\}\times A)\bigr)$ would be an ordinal-indexed union of WO sets and hence WO under $\ACo$, contradicting $\{a\}\times A\eqp A$ and $\neg\WO(A)$. We may therefore define $i(a)<\eta$ to be the \emph{least} ordinal $i<\eta$ for which $g[\{a\}\times A]\cap(\{i\}\times A)$ is not WO.

The fibers $i^{-1}[\{j\}]$ for $j<\eta$ cover $A$. By the same WO-union property under $\ACo$, not every fiber can be WO. Let $i_*<\eta$ be the least ordinal whose fiber $F=i^{-1}[\{i_*\}]$ is not WO. Because $F\subseteq A$ and $\neg\WO(F)$, $\Min(A)$ gives $F\eqp A$, so $\mu=w(A)$ injects into $F$; fix an injection $r:\mu\hookrightarrow F$. For each $\xi<\mu$, put
\[
C_\xi=\{b\in A:(i_*,b)\in g[\{r(\xi)\}\times A]\}\subseteq A.
\]
Since $g$ is injective and $r(\xi)\neq r(\xi')$ for $\xi\neq\xi'$, the subsets $(C_\xi)_{\xi<\mu}$ of $A$ are pairwise disjoint. Because $r(\xi)\in F=i^{-1}[\{i_*\}]$, each $C_\xi$ is in bijection with $g[\{r(\xi)\}\times A]\cap(\{i_*\}\times A)$ and is therefore not WO. By $\Min(A)$, the set of bijections $\{h\in C_\xi^A:h\text{ is bijective}\}$ is nonempty for every $\xi<\mu$. Applying $\ACo$ across $\xi<\mu$ chooses one bijection $h_\xi:A\xrightarrow{\sim}C_\xi$ per index, and $(\xi,x)\mapsto h_\xi(x)$ injects $\mu\times A$ into $A$.

Next let $O=\{i<\eta:g[A^2]\cap(\{i\}\times A)\neq\varnothing\}\subseteq\eta$ be the well-ordered set of occupied column indices of $g$. By $\ACo$, choose one pair $(u_i,v_i)\in A^2$ with $g(u_i,v_i)\in\{i\}\times A$ for each $i\in O$. The sets $W_1=\{u_i:i\in O\}\subseteq A$ and $W_2=\{v_i:i\in O\}\subseteq A$ are surjective images of the well-ordered set $O$, hence WO subsets of $A$, so $|W_1|\le\mu$ and $|W_2|\le\mu$. Because $g(u_i,v_i)$ has first coordinate $i$, the assignment $i\mapsto(u_i,v_i)$ is injective on $O$, embedding $O$ into $W_1\times W_2\inj\mu\times\mu\eqp\mu$ (since $\mu\ge\aleph_0$). Reindexing $O$ into $\mu$ yields
\[
A^2\inj O\times A\inj\mu\times A\inj A.
\]
Fixing an element $a_0\in A$ gives the reverse injections $A\hookrightarrow\mu\times A$, $x\mapsto(0,x)$, and $A\hookrightarrow A^2$, $x\mapsto(x,a_0)$, so Cantor--Bernstein yields $\mu\times A\eqp A\eqp A^2$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
In Section~\ref{sec:ordinal-choice} we proved $\Ha(A)\Rightarrow\NF(A)\Rightarrow\Bound(A)\land\Min(A)$, and Lemma~\ref{lem:bound} gives $\Bound(A)\land\Min(A)\Leftrightarrow\SVC^+(A)\land\ACo\land\Min(A)$. It remains to prove $\SVC^+(A)\land\ACo\land\Min(A)\Rightarrow\Ha(A)$ (compare Can\c{c}ado's direct slice-intersection proof of $\SVC^+(A)\land\ACo\land\Min(A)\Rightarrow\NF(A)$ in \cite[Section~3, lines~54--62]{CancadoSupplement2026}, which stops before surjective images).

Assume $\SVC^+(A)\land\ACo\land\Min(A)$. For any nonempty set $X$, fix $x_0\in X$ and an injection $e:X\hookrightarrow\eta\times A$; since $X\neq\varnothing$, we have $\eta\ge 1$, and sending $z\in e[X]$ to $e^{-1}(z)$ and $z\in(\eta\times A)\setminus e[X]$ to $x_0$ gives a surjection $\eta\times A\twoheadrightarrow X$. Thus $\SVC(A)$ holds.

If $\WO(A)$ holds (say $A\eqp\kappa\in\Ord$), then $\SVC^+(A)$ embeds every set $X$ into $\eta\times\kappa$ for some $\eta\in\Ord$, which is well-orderable, so $\AC$ holds (and conversely $\AC$ implies all four conditions for every nonempty $A$, with the non-WO clauses of $\Ha(A)$ and $\Min(A)$ vacuous).

Suppose now that $\neg\WO(A)$ holds. Applying $\SVC^+(A)$ to $A^2$ provides $\eta\in\Ord$ with $A^2\inj\eta\times A$, so Lemma~\ref{lem:square} yields $\aleph_0\le\mu$ and $\mu\times A\eqp A\eqp A^2$ for $\mu=w(A)$. Now let $B$ be any non-WO set admitting a surjection $q:A\twoheadrightarrow B$. By $\SVC^+(A)$, fix an injection $e:B\hookrightarrow\theta\times A$ for some $\theta\in\Ord$, and let $O=\{i<\theta:e[B]\cap(\{i\}\times A)\neq\varnothing\}\subseteq\theta$. For each $i\in O$, the preimage $(e\circ q)^{-1}[\{i\}\times A]\subseteq A$ is nonempty; applying $\ACo$ across $i\in O$ selects an injection $O\hookrightarrow A$, so $|O|\le w(A)=\mu$. Reindexing $O$ into $\mu$ gives an injection $\iota:B\hookrightarrow O\times A\hookrightarrow\mu\times A\eqp A$. Because $B$ is not WO, its image $\iota[B]\subseteq A$ is a non-WO subset of $A$, so $\Min(A)$ gives $\iota[B]\eqp A$ and hence $B\eqp A$. This establishes $\Ha(A)$, and Proposition~\ref{prop:pp} below supplies $\PP$.
\end{proof}

\begin{proposition}[Partition Principle from $\Ha(A)$]\label{prop:pp}
In $\ZF$, if a nonempty set $A$ satisfies $\Ha(A)$, then $\PP$ holds.
\end{proposition}

\begin{proof}
We recall the slicing deduction of OpenAI \cite[Lemma~7.1]{OpenAIPartition2026}. Let $f:X\twoheadrightarrow Y$ be any surjection. If $Y=\varnothing$, then $X=\varnothing$ and the empty map injects $Y$ into $X$. If $Y\neq\varnothing$, then $X\neq\varnothing$; fix a surjection $s:\eta\times A\twoheadrightarrow X$ by $\SVC(A)$, put $B_i=s[\{i\}\times A]$ for $i<\eta$, and set
\[
Y_i=f[B_i]\setminus\bigcup_{j<i}f[B_j],\qquad S_i=B_i\cap f^{-1}[Y_i]\qquad (i<\eta).
\]
The $Y_i$ are pairwise disjoint and cover $Y$, the sets $(S_i)_{i<\eta}$ are pairwise disjoint in $X$, and $f\restriction S_i:S_i\twoheadrightarrow Y_i$ is surjective for each $i<\eta$. Define $J_i=\{g\in S_i^{Y_i}:g\text{ is injective}\}$. If $\WO(Y_i)$, fix a bijection $Y_i\xrightarrow{\sim}\zeta\in\Ord$; applying $\ACo$ to the $\zeta$-indexed fibers of $f\restriction S_i$ yields an injection $Y_i\hookrightarrow S_i$, so $J_i\neq\varnothing$ (including $Y_i=\varnothing$). If $\neg\WO(Y_i)$, then $\neg\WO(S_i)$ as $S_i$ surjects onto $Y_i$, and both $S_i$ and $Y_i$ are nonempty surjective images of $A$ (redirecting elements of $A$ whose image in $B_i$ falls outside $S_i$ to one fixed point of $S_i$), so the homogeneous-image clause of $\Ha(A)$ gives $Y_i\eqp A\eqp S_i$ and again $J_i\neq\varnothing$. Applying $\ACo$ to $(J_i)_{i<\eta}$ selects one injection $g_i:Y_i\hookrightarrow S_i$ per slice, and $\bigcup_{i<\eta}g_i:Y\hookrightarrow X$ is injective.
\end{proof}

\begin{remark}[Local reflection of ordinal choice]\label{rem:local-choice}
Assume $\SVC(A)$. To test $\ACo$ it suffices to consider families of nonempty subsets of $A$ \cite[Proposition~3.6]{RyanSmith2025}. Indeed, suppose we can choose from every such ordinal-indexed family. For a nonzero ordinal $\delta$ and arbitrary nonempty $E_i$ ($i<\delta$), fix one surjection $s:\eta\times A\twoheadrightarrow\bigcup_{i<\delta}E_i$. Take the least $j_i<\eta$ with $s(j_i,a)\in E_i$ for some $a\in A$. Choose from the subsets $\{a\in A:s(j_i,a)\in E_i\}$, then apply $s$. The empty family is immediate. The converse follows by restriction. By \cite[Proposition~3.2 and Corollary~3.3]{RyanSmith2025}, even lengths below the Lindenbaum number of $A$ suffice. This is the least nonzero ordinal that is not a surjective image of $A$.

For comparison, Ryan-Smith \cite[Propositions~3.17 and~3.20 and Question~3.18]{RyanSmith2025} studies local forms of $\PP$. Question~3.18 asks whether $\SVC^+(A)$ and $\PP\restriction A$ (reverse injections for surjections between subsets of $A$) imply $\ACo$. Lemma~\ref{lem:bound} uses a lower bound by the same ordinal as in the upper bound. It does not settle that question.
\end{remark}

\section{Two-coordinate cardinal records and finite bases}\label{sec:order}

When $\Ha(A)$ (equivalently $\NF(A)$) holds for a non-WO set $A$, Lemma~\ref{lem:square} turns Can\c{c}ado's symmetric-model coordinate description \cite[Sections~3.1--3.2, equations~(1)--(5)]{CancadoReport2026} into an internal $\ZF$ classification (written here with the ordinal summand first and the product coefficient second, reversing the axis order of \cite{CancadoReport2026}).

\begin{theorem}[Two-coordinate cardinal order]\label{thm:order}
In $\ZF$, assume that $A$ is not well-orderable and satisfies $\Ha(A)$, and put $\mu=w(A)$. Define the class
\[
\mathcal{D}=\{(x,0):x\text{ a WO cardinal}\}\ \cup\ \{(x,y):x,y\text{ WO cardinals},\ \mu\le y\le x\},
\]
ordered componentwise by $(x,y)\le(x',y')\iff(x\le x'\land y\le y')$. Then $(x,y)\mapsto\scard(x\sqcup(y\times A))$ is an order isomorphism from $(\mathcal{D},\le)$ onto the class of all Scott cardinalities ordered by $\cle$. For every set $X$, the unique pair $(x,y)\in\mathcal{D}$ representing $\scard(X)$ satisfies $x=w(X)$, while $y$ is the largest WO cardinal $\lambda$ satisfying $\lambda\times A\inj X$.
\end{theorem}

\begin{proof}
To check surjectivity onto all cardinalities, let $X$ be any set and write $X\eqp\alpha\sqcup(\beta\times A)$ by $\NF(A)$ (Theorem~\ref{thm:main}). If $\beta=0$, then $X\eqp|\alpha|\sqcup(0\times A)$ with $(|\alpha|,0)\in\mathcal{D}$. If $\beta>0$, put $y=\max(\mu,|\beta|)$ and $x=\max(y,|\alpha|)$, so $(x,y)\in\mathcal{D}$. First, $\beta\times A\eqp y\times A$: when $|\beta|\ge\mu$, we have $|\beta|=y$ so $\beta\times A\eqp y\times A$ directly, whereas when $1\le|\beta|<\mu$, Theorem~\ref{thm:main} gives $A\inj\beta\times A\inj\mu\times A\eqp A$ and hence $\beta\times A\eqp A\eqp\mu\times A=y\times A$ by Cantor--Bernstein. Furthermore, fixing $a_0\in A$ embeds $y$ into $y\times A$, and since $y\ge\mu\ge\aleph_0$ we have $y\sqcup y\eqp y$, so
\[
y\sqcup(y\times A)\inj(y\times A)\sqcup(y\times A)\eqp(y\sqcup y)\times A\eqp y\times A,
\]
whence $y\sqcup(y\times A)\eqp y\times A$. If $|\alpha|\ge y$, then $x=|\alpha|$. Otherwise $x=y$ and both $|\alpha|\sqcup(y\times A)$ and $x\sqcup(y\times A)$ are equipotent to $y\times A$ by the same absorption. Thus $X\eqp x\sqcup(y\times A)$.

Next we compute both invariant coordinates on $S=x\sqcup(y\times A)$ for $(x,y)\in\mathcal{D}$. When $y=0$, $S\eqp x$ has $w(S)=x$, and no $\lambda\times A$ with $\lambda\ge 1$ can embed into the WO set $x$, so the largest WO cardinal $\lambda$ with $\lambda\times A\inj S$ is $0=y$. Assume now that $\mu\le y\le x$. Clearly $x\hookrightarrow S$, so $w(S)\ge x$. Conversely, for any WO subset $W\subseteq S$, write $W=W_0\sqcup W_1$ with $W_0\subseteq x$ and $W_1\subseteq y\times A$. Exactly as in Lemma~\ref{lem:bound}, fixing a well-ordering of $W_1$ well-orders its second-coordinate image $B\subseteq A$ by least preimages, so $|B|\le w(A)=\mu$ and $W_1$ injects into $y\times\mu\eqp y$ (since $y\ge\mu\ge\aleph_0$). Thus $|W|=|W_0\sqcup W_1|\le|x\sqcup y|=x$, giving $w(S)=x$. Notice that taking $x=y$ in this calculation gives $w(y\times A)=y$ whenever $y\ge\mu$.

For the second coordinate, inclusion gives $y\times A\inj S$. Suppose an initial ordinal $\lambda$ admits an injection $e:\lambda\times A\hookrightarrow S$. For each $\xi<\lambda$ let
\[
P_\xi=\{p\in y\times A:(1,p)\in e[\{\xi\}\times A]\}.
\]
If $P_\xi$ were empty, the entire image of that row would lie in $\{0\}\times x$, well-ordering $A$. Thus every $P_\xi$ is nonempty. Applying $\ACo$ across $\xi<\lambda$ selects one $p_\xi\in P_\xi$ per row. The rows have disjoint images, so $\xi\mapsto p_\xi$ injects $\lambda$ into $y\times A$. Hence $\lambda\le w(y\times A)=y$, proving the second assertion.

Because both invariants $w(X)$ and $\max\{\lambda:\lambda\times A\inj X\}$ are monotone with respect to $\inj$, we have $\scard(x\sqcup(y\times A))\cle\scard(x'\sqcup(y'\times A))$ only if $x\le x'$ and $y\le y'$, while coordinate inclusions give the reverse implication. Antisymmetry (Cantor--Bernstein) yields bijectivity.
\end{proof}

\begin{corollary}[Can\c{c}ado's finite basis {\cite[Section~2, Theorem~2.3, Lemma~2.5 and Corollaries~2.6--2.7]{CancadoReport2026}}]
In $\ZF$,\label{cor:fb} assume that $A$ is not well-orderable and satisfies $\Ha(A)$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item Every nonempty set $\mathcal{C}$ of Scott cardinalities has finitely many $\cle$-minimal members, and every $\kappa\in\mathcal{C}$ satisfies $\kappa_0\cle\kappa$ for at least one minimal member $\kappa_0\in\mathcal{C}$.
\item Every nonempty set family $\mathcal{F}$ admits a finite subset $\mathcal{F}_0\subseteq\mathcal{F}$ such that for every $X\in\mathcal{F}$ there exists $U\in\mathcal{F}_0$ with $U\inj X$; every sequence $(X_n)_{n<\omega}$ admits indices $i<j<\omega$ with $X_i\inj X_j$; and all $24$ cardinal well-foundedness principles of Blass and Kulshreshtha \cite[Definition~4.1 and Proposition~9.8]{BlassKulshreshtha2026} hold.
\end{enumerate}
\end{corollary}

\begin{proof}
By Replacement on the unique coordinate records of Theorem~\ref{thm:order}, $\mathcal{C}$ corresponds to a nonempty set $R\subseteq\mathcal{D}$. The lexicographic order well-orders the set $R$ and refines the componentwise order $\le$, so the lexicographically least element of any nonempty subset of $R$ is $\le$-minimal in that subset. Applying this observation to $\{p\in R:p\le q\}$ for each $q\in R$ shows that every member of $R$ lies above a minimal member of $R$. Any antichain $K\subseteq R$ must have pairwise distinct first coordinates; if $K$ were infinite, repeatedly taking the element of $K$ with least unused first coordinate would produce a strictly increasing sequence $x_0<x_1<x_2<\dots$ of first coordinates, forcing $y_0>y_1>y_2>\dots$ by pairwise incomparability, an infinite descending sequence of ordinals. Hence every antichain in $R$---in particular the set $R_{\min}$ of minimal records of $R$---is finite, proving~(1).

For~(2), apply~(1) to $\mathcal{C}=\{\scard(X):X\in\mathcal{F}\}$; finite choice in $\ZF$ selects one representative $U\in\mathcal{F}$ for each of the finitely many minimal cardinalities in $\mathcal{C}$, without choosing simultaneous injections into all $X\in\mathcal{F}$. Given a sequence $(X_n)_{n<\omega}$, choose $\mathcal{F}_0\subseteq\{X_n:n<\omega\}$ finite and coinitial, let $i_U=\min\{n<\omega:X_n=U\}$ for each $U\in\mathcal{F}_0$, and put $j=1+\max_{U\in\mathcal{F}_0}i_U$; some $U\in\mathcal{F}_0$ injects into $X_j$, giving $i_U<j$ and $X_{i_U}=U\inj X_j$. Finally, Proposition~\ref{prop:pp} supplies $\PP$, under which all $24$ well-foundedness variants of \cite[Definition~4.1]{BlassKulshreshtha2026} coincide with existence of minimal elements in nonempty sets of cardinals by \cite[Proposition~9.8]{BlassKulshreshtha2026}.
\end{proof}

A two-coordinate descending-ordinal observation already appears in a two-point discrete sheaf topos example of Feldman and Orhon \cite[pp.~6--7]{FeldmanOrhon2008}. Theorem~1 of \cite{FeldmanOrhon2008} (with Blass's Appendix there) proves in $\ZF$ that any fixed finite bound $k$ on the sizes of all cardinal antichains implies $\AC$; Section~\ref{sec:antichains} below quantifies the unbounded finite maximal-antichain sizes occurring under $\Ha(A)$.

\begin{proposition}[Squares of non-well-orderable sets {\cite[Section~3.2, equation~(5)]{CancadoReport2026}}]\label{prop:squares}
In $\ZF$, assume that $A$ is not well-orderable and satisfies $\Ha(A)$. For every non-WO set $X$ with first coordinate $x=w(X)$,
\[
X^2\eqp x\times A.
\]
Consequently, a non-WO set $X$ satisfies $X^2\eqp X$ if and only if its record in $\mathcal{D}$ is $(x,x)$, whereas for every WO cardinal $x>\mu=w(A)$ the set $x\sqcup A$ has record $(x,\mu)$ and strictly larger square $(x\sqcup A)^2\eqp x\times A$ of record $(x,x)$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:order}, write $X\eqp x\sqcup(y\times A)$ with $\mu\le y\le x$. Since $x\inj X$ and $A\inj y\times A\inj X$, taking Cartesian products gives $x\times A\inj X\times X=X^2$. Conversely, $X\eqp x\sqcup(y\times A)\inj x\sqcup(x\times A)\eqp x\times A$ (as shown in the proof of Theorem~\ref{thm:order}), and therefore
\[
X^2\inj(x\times A)^2\eqp x^2\times A^2\eqp x\times A
\]
because $x\ge\mu\ge\aleph_0$ gives $x^2\eqp x$ and Theorem~\ref{thm:main} gives $A^2\eqp A$. Cantor--Bernstein yields $X^2\eqp x\times A$, whose unique record in $\mathcal{D}$ is $(x,x)$. Comparing $(x,x)$ with the record $(x,y)$ of $X$ proves both remaining assertions.
\end{proof}

\section{Extending a prescribed cardinal antichain}\label{sec:antichains}

Throughout this section, assume $\Ha(A)$ with $\neg\WO(A)$ and put $\mu=w(A)$. By Theorem~\ref{thm:order}, cardinal antichains correspond to antichains in $(\mathcal{D},\le)$. Let
\[
D=\{0\}\cup\{y:y\text{ is a WO cardinal with }\mu\le y\}
\]
be the class of permissible second coordinates. For any ordered interval $I$ of WO cardinals (or of $D$), write $\ell(I)\in\mathbb{N}\cup\{\infty\}$ for its cardinality if finite and $\infty$ otherwise, including when $I$ is an unbounded proper-class tail, and set $\lceil\infty/2\rceil=\infty$. A \emph{maximal antichain} means an antichain in $\mathcal{D}$ to which no record of $\mathcal{D}$ can be adjoined without creating a comparable pair; by Corollary~\ref{cor:fb}, every antichain in $\mathcal{D}$ is a finite set.

\begin{theorem}[Maximal antichain sizes extending a prescribed antichain]\label{thm:gap}
In $\ZF$, assume that $A$ is not well-orderable and satisfies $\Ha(A)$, and put $\mu=w(A)$. Let $F=\{(x_i,y_i):1\le i\le m\}\subseteq\mathcal{D}$ ($m\ge 1$) be a nonempty antichain listed in strictly increasing order $x_1<x_2<\dots<x_m$ (so $y_1>y_2>\dots>y_m$). Define
\begin{align*}
r_0 &= \bigl\lceil\ell\bigl(D\cap(y_1,x_1)\bigr)/2\bigr\rceil,\\
r_i &= \min\bigl\{\ell\bigl((x_i,x_{i+1})_{\WO}\bigr),\ \ell\bigl(D\cap(y_{i+1},y_i)\bigr)\bigr\}\qquad (1\le i<m),\\
r_m &= \ell\bigl(D\cap[0,y_m)\bigr),
\end{align*}
where $(s,t)_{\WO}$ denotes the class of WO cardinals strictly between $s$ and $t$. Then the cardinalities of maximal antichains in $\mathcal{D}$ containing $F$ are precisely the finite integers $M$ satisfying
\begin{equation}\label{eq:gap-interval}
m+\#\{i\in\{0,\dots,m\}:r_i>0\}\ \le\ M\ \le\ m+\sum_{i=0}^m r_i,
\end{equation}
where an upper bound containing $\infty$ permits every finite integer $M\ge m+\#\{i:r_i>0\}$.
\end{theorem}

\begin{proof}
Any record $(x,y)\in\mathcal{D}\setminus F$ incomparable with every member of $F$ must satisfy $x\notin\{x_1,\dots,x_m\}$ and fall into one of $m+1$ disjoint gap regions $G_0,G_1,\dots,G_m$:
\begin{itemize}[leftmargin=2em]
\item $G_0=\{(x,y)\in\mathcal{D}:x<x_1\text{ and }y>y_1\}$ (for $x<x_1$, incomparability with $(x_1,y_1)$ forces $y>y_1$, which then implies $y>y_1>\dots>y_m$ and $x<x_1<\dots<x_m$, giving incomparability with all of $F$);
\item for $1\le i<m$, $G_i=\{(x,y)\in\mathcal{D}:x_i<x<x_{i+1}\text{ and }y_{i+1}<y<y_i\}$ (since $y<y_i\le x_i<x$, every pair $(x,y)$ in the Cartesian product $(x_i,x_{i+1})_{\WO}\times(D\cap(y_{i+1},y_i))$ automatically satisfies $y=0$ or $\mu\le y<x$, hence belongs to $\mathcal{D}$ and is incomparable with all of $F$);
\item $G_m=\{(x,y)\in\mathcal{D}:x>x_m\text{ and }0\le y<y_m\}$ (again $y<y_m\le x_m<x$ puts the entire rectangle $(x_m,\infty)_{\WO}\times(D\cap[0,y_m))$ inside $\mathcal{D}$ and incomparable with all of $F$).
\end{itemize}
Whenever $0\le i<j\le m$, every $(x,y)\in G_i$ and $(x',y')\in G_j$ satisfy $x<x_{i+1}\le x_j<x'$ and $y>y_{i+1}\ge y_j>y'$, so points in distinct gaps are automatically incomparable. An antichain $F\cup\bigcup_{i=0}^m E_i$ ($E_i\subseteq G_i$) is therefore maximal in $\mathcal{D}$ if and only if each $E_i$ is a maximal antichain in $(G_i,\le)$.

For $1\le i\le m$ write the rectangular gap as $I_x\times I_y$ using the intervals above. Its capacity is $r_i=\min\{\ell(I_x),\ell(I_y)\}$, since the last gap has unbounded first axis. If $r_i=0$ the empty set is its unique maximal antichain. Otherwise a maximal antichain is nonempty and uses distinct elements on each axis, so its size is between $1$ and $r_i$. For every finite $k$ in that range, let $u_1<\dots<u_k$ and $v_1<\dots<v_k$ be the first $k$ elements of the respective axes. Take
\[
E_i=\{(u_s,v_{k+1-s}):1\le s\le k\}.
\]
These $k$ points are pairwise incomparable. A point sharing either coordinate with a selected point is comparable to that point. Every other point exceeds both $u_k$ and $v_k$ in its corresponding coordinates, so it dominates the entire selection. This proves maximality even for the unbounded last gap.

Now consider the triangular left gap $G_0=\{(x,y)\in\mathcal{D}:y_1<y\le x<x_1\}$. Because $y>y_1\ge 0$, every $(x,y)\in G_0$ satisfies $y\ge\mu$, and therefore both $x$ and $y$ lie in $J=D\cap(y_1,x_1)$; conversely every pair $(x,y)\in J^2$ with $y\le x$ lies in $G_0$. If $\ell(J)=0$ ($r_0=0$), then $G_0=\varnothing$. Suppose $\ell(J)>0$ ($r_0\ge 1$). For any nonempty antichain $E_0=\{(x'_1,y'_1),\dots,(x'_k,y'_k)\}\subseteq G_0$ listed with $x'_1<\dots<x'_k$, we must have $y'_1>\dots>y'_k$ and $y'_1\le x'_1$, yielding at least $2k-1$ distinct elements in the chain
\[
y'_k<y'_{k-1}<\dots<y'_1\le x'_1<x'_2<\dots<x'_k
\]
in $J$ (with $y'_1$ and $x'_1$ counting as one element if $y'_1=x'_1$ and two if $y'_1<x'_1$). Hence $2k-1\le\ell(J)$, which means $1\le k\le\lceil\ell(J)/2\rceil=r_0$. Conversely, for every finite integer $k$ with $1\le k\le r_0$, we have $2k-1\le\ell(J)$; let $t_1<t_2<\dots<t_{2k-1}$ be the first $2k-1$ elements of $J$ and set
\[
E_0=\{(t_{k+j},t_{k-j}):0\le j<k\}\subseteq G_0.
\]
These $k$ points form an antichain. Any $(x,y)\in G_0$ with $y\ge t_k$ dominates $(t_k,t_k)$ because $x\ge y$. Otherwise $y=t_{k-j}$ for some $1\le j<k$, so $(x,y)$ shares its second coordinate with a selected point and is comparable to it. This proves maximality.

Consequently, each gap $G_i$ with $r_i=0$ contributes $0$ points and each gap $G_i$ with $r_i>0$ independently contributes any finite integer $k_i$ with $1\le k_i\le r_i$. Summing $m+\sum_{i=0}^m k_i$ over all independent choices yields \eqref{eq:gap-interval}.
\end{proof}

\begin{example}[Maximality test, concrete $\{4,5\}$ interval, and full positive finite spectrum]\label{ex:antichain-sizes}
Under the hypotheses of Theorem~\ref{thm:gap}, a nonempty antichain $F$ is already maximal in $\mathcal{D}$ if and only if $r_0=\dots=r_m=0$, that is, $y_m=0$, $D\cap(y_1,x_1)=\varnothing$, and at each interior step $1\le i<m$ either $x_{i+1}=x_i^+$ or $y_i$ and $y_{i+1}$ are consecutive in $D$. Write $\mu_n$ for the $n$th successive initial ordinal starting at $\mu_0=\mu$ ($\mu_{n+1}=\mu_n^+$). For the two-element antichain $F=\{(\mu_4,\mu_2),(\mu_8,0)\}$, we have $D\cap(\mu_2,\mu_4)=\{\mu_3\}$ so $r_0=\lceil 1/2\rceil=1$; $(\mu_4,\mu_8)_{\WO}=\{\mu_5,\mu_6,\mu_7\}$ and $D\cap(0,\mu_2)=\{\mu_0,\mu_1\}$ so $r_1=\min\{3,2\}=2$; and $D\cap[0,0)=\varnothing$ so $r_2=0$. Equation~\eqref{eq:gap-interval} shows that the maximal antichains extending $F$ have sizes in $[2+2,\ 2+3]=\{4,5\}$.

Starting with no prescribed points, every positive finite integer $k\ge 1$ occurs as the size of a maximal antichain in $\mathcal{D}$: for $k=1$ take $\{(0,0)\}$ (which lies below every $(x,y)\in\mathcal{D}$), and for $k\ge 2$ pair the first $k$ elements $0<\mu_0<\dots<\mu_{k-2}$ of $D$ in decreasing order with $\mu_{k-2}<\mu_{k-1}<\dots<\mu_{2k-3}$ to obtain $\{(\mu_{k-2+j},\mu_{k-2-j}):0\le j\le k-2\}\cup\{(\mu_{2k-3},0)\}$, which satisfies the maximality test above ($r_0=\dots=r_k=0$). Thus our hypotheses imply the full positive-integer spectrum. Kach \cite{Kach2011} asks for models realizing prescribed infinite spectra containing $1$. This conditional calculation supplies no model.
\end{example}

\section{Exponent collapse and comparison of powers}\label{sec:exponents}

We first isolate two facts in $\ZF+\ACo$ that require neither $\Ha(A)$ nor any non-WO parameter, separating the pure ordinal-choice comparison from the full normal-form collapse.

\begin{lemma}[Restriction to separating coordinates]\label{lem:sep}
In $\ZF+\ACo$, for all sets $X$ and $Y$,
\[
w(Y^X)=w\bigl(w(Y)^{w(X)}\bigr),
\]
where exponentiation inside $w(\cdot)$ denotes the actual set of functions.
\end{lemma}

\begin{proof}
Put $\lambda=w(X)$ and $b=w(Y)$. If $X=\varnothing$, then $\lambda=0$ and both $Y^\varnothing$ and $b^0$ equal $\{\varnothing\}$, so both sides equal $1$ (including $Y=\varnothing$). If $X\neq\varnothing$ and $Y=\varnothing$, then $\lambda\ge 1$ and $b=0$, so $\varnothing^X=\varnothing=0^\lambda$ and both sides equal $0$.

Assume now that $X\neq\varnothing$ and $Y\neq\varnothing$, so $\lambda\ge 1$ and $b\ge 1$. Fix injections $u:\lambda\hookrightarrow X$ and $v:b\hookrightarrow Y$, and put $y_0=v(0)\in Y$. Extending each $g\in b^\lambda$ to $\tilde{g}\in Y^X$ by $\tilde{g}(u(\xi))=v(g(\xi))$ for $\xi<\lambda$ and $\tilde{g}(x)=y_0$ for $x\in X\setminus u[\lambda]$ embeds $b^\lambda$ into $Y^X$, yielding $w(b^\lambda)\le w(Y^X)$.

For the reverse inequality, let $\mathcal{F}\subseteq Y^X$ be any WO family of functions and fix a well-ordering $<_{\mathcal{F}}$ of $\mathcal{F}$. On the well-ordered set of strict pairs $P=\{(f,g)\in\mathcal{F}^2:f<_{\mathcal{F}}g\}$, each set $\{x\in X:f(x)\neq g(x)\}$ is nonempty; applying $\ACo$ across $(f,g)\in P$ selects a distinguishing input $x_{f,g}\in X$ for every pair. Then $U=\{x_{f,g}:(f,g)\in P\}\subseteq X$ is a surjective image of $P$, hence WO by least preimages, so $|U|\le w(X)=\lambda$; fix an injection $\iota_U:U\hookrightarrow\lambda$. Likewise $V=\{f(x):f\in\mathcal{F},\ x\in U\}\subseteq Y$ is a surjective image of the well-ordered set $\mathcal{F}\times U$, hence WO of size at most $w(Y)=b$; fix an injection $\iota_V:V\hookrightarrow b$. Because $b\ge 1$ contains $0$, mapping each $f\in\mathcal{F}$ to $\hat{f}\in b^\lambda$ defined by
\[
\hat{f}(\xi)=\begin{cases}
\iota_V\bigl(f(\iota_U^{-1}(\xi))\bigr), & \xi\in\iota_U[U],\\
0, & \xi\in\lambda\setminus\iota_U[U],
\end{cases}
\]
is injective on $\mathcal{F}$ (even when $|\mathcal{F}|\le 1$, where $P=U=V=\varnothing$). Thus $|\mathcal{F}|\le w(b^\lambda)$ for every WO family $\mathcal{F}\subseteq Y^X$, giving $w(Y^X)\le w(b^\lambda)$.
\end{proof}

\begin{proposition}[Exponent comparison under ordinal choice alone]\label{prop:aco-compare}
In $\ZF+\ACo$, for all sets $X$ and $Z$,
\begin{equation}\label{eq:aco-compare}
w(X)\le w(Z)\quad\Longleftrightarrow\quad \forall b\ge 1\text{ a WO cardinal},\quad w(b^X)\le w(b^Z).
\end{equation}
More explicitly, when $\lambda=w(Z)<w(X)$:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item \emph{(Finite base-$2$ test.)} If $\lambda=n<\omega$, then $Z\eqp n$ is finite with $2^Z\eqp 2^n$ of finite cardinality $2^n$, whereas $n+1\inj X$ yields $2^{n+1}\inj 2^X$, so $w(2^Z)=2^n<2^{n+1}\le w(2^X)$ and $2^X\not\inj 2^Z$.
\item \emph{(Singular-base separation.)} If $\lambda\ge\aleph_0$ and $\delta=\lambda^+\le w(X)$, there exists an infinite initial ordinal $b>\delta$ of cofinality $\delta$ such that $w(b^\lambda)=b$ and $b^+\le w(b^\delta)$, whence $w(b^Z)=b<b^+\le w(b^X)$ and $b^X\not\inj b^Z$.
\end{enumerate}
\end{proposition}

\begin{proof}
For the forward direction of \eqref{eq:aco-compare}, assume $w(X)\le w(Z)$ and let $b\ge 1$ be any WO cardinal. Extending functions $w(X)\to b$ constantly by $0\in b$ on $w(Z)\setminus w(X)$ gives $b^{w(X)}\inj b^{w(Z)}$, so Lemma~\ref{lem:sep} yields $w(b^X)=w(b^{w(X)})\le w(b^{w(Z)})=w(b^Z)$.

For the reverse direction, assume $\lambda=w(Z)<w(X)$.

In case~(1), suppose $\lambda=n<\omega$. Fix an injection $u:n\hookrightarrow Z$. No element can lie in $Z\setminus u[n]$, because adjoining a single point $z_*\in Z\setminus u[n]$ would extend $u$ to an injection $n+1\hookrightarrow Z$, contradicting $w(Z)=n$. Thus $u:n\xrightarrow{\sim}Z$ is a bijection, so $2^Z\eqp 2^n$ is a finite set of cardinality $2^n$ and $w(2^Z)=2^n$. On the other hand, $w(X)>n$ means $n+1\inj X$; extending functions $(n+1)\to 2$ constantly by $0$ outside an embedded copy of $n+1$ in $X$ gives $2^{n+1}\inj 2^X$. Hence $w(2^X)\ge 2^{n+1}>2^n=w(2^Z)$, contradicting the right-hand side of \eqref{eq:aco-compare} at $b=2$. In particular $2^X\not\inj 2^Z$.

In case~(2), suppose $\lambda\ge\aleph_0$ and put $\delta=\lambda^+\le w(X)$. We adapt the singular-base comparison of Can\c{c}ado \cite[Section~3.7]{CancadoReport2026} to WO subfamilies of function spaces without well-ordering $b^\lambda$ or $b^\delta$. Under $\ACo$, the successor cardinal $\delta=\lambda^+$ is regular: if a subset $C\subseteq\delta$ of order type $\gamma<\delta$ (so $|\gamma|\le\lambda$) were cofinal in $\delta$, then $\delta=\bigcup_{\xi\in C}\xi$ with $|\xi|\le\lambda$ for each $\xi\in C$, and choosing one injection $\xi\hookrightarrow\lambda$ per $\xi\in C$ by $\ACo$ would inject $\delta$ into $C\times\lambda\inj\lambda\times\lambda\eqp\lambda$, impossible.

Define a strictly increasing sequence of infinite initial ordinals $(b_i)_{i<\delta}$ by transfinite recursion: set $b_0=\delta^+$, $b_{i+1}=w(b_i^\lambda)^+$ for $i<\delta$, and $b_i=\sup_{j<i}b_j$ for nonzero limit ordinals $i<\delta$ (a supremum of initial ordinals is an initial ordinal in $\ZF$). Put $b=\sup_{i<\delta}b_i$, an infinite initial ordinal strictly above $\delta$ satisfying $b_i<b_{i+1}<b$ for all $i<\delta$, since constant functions embed $b_i$ into $b_i^\lambda$. This sequence witnesses $\operatorname{cf}(b)\le\delta$. Conversely, for any cofinal subset of $b$, sending each point to the least $i$ with $b_i$ above it gives a cofinal image in $\delta$. Regularity forces the subset to have size at least $\delta$, so $\operatorname{cf}(b)=\delta$.

To verify $w(b^\lambda)=b$, note first that constant functions embed $b\hookrightarrow b^\lambda$, so $b\le w(b^\lambda)$. For every function $f:\lambda\to b$, its range $f[\lambda]$ cannot be cofinal in $b$: otherwise assigning to each $\xi<\lambda$ the least $i<\delta$ with $f(\xi)<b_i$ would produce a cofinal subset of $\delta$ of cardinality at most $\lambda$, contradicting regularity of $\delta$. Thus each $f\in b^\lambda$ has a least index $i(f)<\delta$ with $f[\lambda]\subseteq b_{i(f)}$. Given any WO subfamily $\mathcal{F}\subseteq b^\lambda$ with a fixed well-ordering $<_{\mathcal{F}}$, each piece $\mathcal{F}_i=\{f\in\mathcal{F}:i(f)=i\}\subseteq b_i^\lambda$ ($i<\delta$) is well-ordered by $<_{\mathcal{F}}$ and therefore has cardinality at most $w(b_i^\lambda)<b_{i+1}\le b$. Applying $\ACo$ across $i<\delta$ selects injections $\psi_i:\mathcal{F}_i\hookrightarrow b$, and $f\mapsto(i(f),\psi_{i(f)}(f))$ injects $\mathcal{F}$ into $\delta\times b\eqp b$ (since $b>\delta\ge\aleph_1$). Hence $w(b^\lambda)=b$.

To exhibit $b^+\inj b^\delta$, use $\ACo$ to select one injection $j_\xi:\xi\hookrightarrow b$ for each ordinal $\xi<b^+$. Define $(f_\xi)_{\xi<b^+}$ in $b^\delta$ by transfinite recursion on $\xi<b^+$:
\[
f_\xi(i)=\min\bigl(b\setminus\{f_\eta(i):\eta<\xi,\ j_\xi(\eta)<b_i\}\bigr)\qquad (i<\delta).
\]
At each $i<\delta$, the index set $\{\eta<\xi:j_\xi(\eta)<b_i\}$ injects via $j_\xi$ into $b_i$, so $\{f_\eta(i):\eta<\xi,\ j_\xi(\eta)<b_i\}\subseteq b$ is a WO subset of $b$ of cardinality at most $|b_i|<b$; its complement in $b$ is therefore nonempty and $f_\xi(i)<b$ is well-defined. Whenever $\eta<\xi<b^+$, we have $j_\xi(\eta)<b=\sup_{i<\delta}b_i$, so choosing $i<\delta$ with $j_\xi(\eta)<b_i$ forces $f_\xi(i)\neq f_\eta(i)$. Thus $\xi\mapsto f_\xi$ injects $b^+$ into $b^\delta$. Because $\delta\le w(X)$, Lemma~\ref{lem:sep} and the forward monotonicity of $w(b^{\cdot})$ give
\[
w(b^Z)=w(b^\lambda)=b<b^+\le w(b^\delta)\le w(b^{w(X)})=w(b^X),
\]
proving both~(2) and the reverse direction of \eqref{eq:aco-compare}.
\end{proof}

We now return to $\Ha(A)$ with $\neg\WO(A)$ to deduce universal exponent collapse and the all-base injection test across arbitrary nonempty bases, replacing the supported-name calculation of Can\c{c}ado \cite[Section~3.3, equations~(7)--(10)]{CancadoReport2026} by an internal rank and square-absorption argument.

\begin{lemma}[Power-set embedding of the seed]\label{lem:power}
In $\ZF$, if $A$ is not well-orderable and satisfies $\Ha(A)$, then $A\inj\pw(\mu)$ for $\mu=w(A)$.
\end{lemma}

\begin{proof}
In the cumulative hierarchy $(V_\xi)_{\xi\in\Ord}$, some stage $V_\zeta$ contains $A$ as a subset and is therefore not WO. Let $\xi\in\Ord$ be the least ordinal such that $\neg\WO(V_\xi)$. Note that $V_0=\varnothing$ is WO, and $\xi$ cannot be a nonzero limit ordinal because $V_\xi=\bigcup_{\gamma<\xi}V_\gamma$ would then be an ordinal-indexed union of WO sets and hence WO under $\ACo$. Thus $\xi=\gamma+1$ is a successor ordinal with $\WO(V_\gamma)$ and $\neg\WO(V_{\gamma+1})$. Fixing a bijection $V_\gamma\xrightarrow{\sim}\theta\in\Ord$ transfers $V_{\gamma+1}=\pw(V_\gamma)$ to a non-WO power set $\pw(\theta)$.

By Theorem~\ref{thm:main}, $A$ has the least non-WO cardinality, so there exists an injection $e:A\hookrightarrow\pw(\theta)$. Put
\[
S=\bigl\{\min(e(a)\mathbin{\triangle}e(a')):(a,a')\in A^2,\ a\neq a'\bigr\}\subseteq\theta.
\]
The well-ordered set $S$ is a surjective image of $\{(a,a')\in A^2:a\neq a'\}\subseteq A^2$. Applying $\ACo$ across $\alpha\in S$ selects one witnessing pair in $A^2$ per coordinate, injecting $S$ into $A^2\eqp A$ (Theorem~\ref{thm:main}), so $|S|\le w(A)=\mu$. Fixing an injection $\iota:S\hookrightarrow\mu$, the restricted map $A\to\pw(\mu)$, $a\mapsto\iota[e(a)\cap S]$, remains injective because any distinct $a,a'\in A$ differ at $\min(e(a)\mathbin{\triangle}e(a'))\in S$.
\end{proof}

\begin{remark}[Internal linear orderability]\label{rem:linear-order}
Order subsets of $\mu$ lexicographically by their characteristic functions, using the least differing ordinal. Under $\Ha(A)$ with $\neg\WO(A)$, Lemma~\ref{lem:power} and $\NF(A)$ now linearly order any set $X$ via its normal form. Ordering the union of a family of nonempty finite sets and taking each member's least element gives a choice function. For the first Kinna--Wagner principle, encode $X$ in the power set of an ordinal of order type $\alpha+\beta+\mu$. In these three disjoint blocks encode an ordinal summand point by its singleton in the first block, and $(i,a)$ by the singleton for $i$ in the second block together with the code of $a$ in the third. This is injective. Compare Can\c{c}ado \cite[Section~3.5]{CancadoReport2026} in the concrete model. In Section~\ref{sec:sections}, even a linearly ordered index set can have an infinite-fiber family without a choice function under these hypotheses.
\end{remark}

\begin{theorem}[Universal exponent collapse and all-base comparison]\label{thm:profile}
In $\ZF$, assume that $A$ is not well-orderable and satisfies $\Ha(A)$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item For all sets $X$ and $Y$,
\[
Y^X\eqp Y^{w(X)}.
\]
In particular, for $\mu=w(A)$ one has $\mu\prec A$ yet $Y^\mu\eqp Y^A$ for every set $Y$.
\item For all sets $X$ and $Z$,
\begin{equation}\label{eq:compare}
\bigl(\forall Y\neq\varnothing,\quad Y^X\inj Y^Z\bigr)\quad\Longleftrightarrow\quad w(X)\le w(Z).
\end{equation}
Consequently, $(\forall Y,\ Y^X\eqp Y^Z)\iff(\forall Y\neq\varnothing,\ Y^X\eqp Y^Z)\iff w(X)=w(Z)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), if $\WO(X)$, then $X\eqp w(X)$ gives $Y^X\eqp Y^{w(X)}$ directly. Because $w(X)=0\iff X=\varnothing$, the empty base $Y=\varnothing$ satisfies $\varnothing^X=\{\varnothing\}=\varnothing^{w(X)}$ when $X=\varnothing$ and $\varnothing^X=\varnothing=\varnothing^{w(X)}$ when $X\neq\varnothing$; a singleton base $|Y|=1$ satisfies $|Y^X|=1=|Y^{w(X)}|$ for all $X$.

Assume now that $\neg\WO(X)$ and $Y$ contains at least two distinct elements ($2\inj Y$). By Theorem~\ref{thm:order}, $X\eqp x\sqcup(y\times A)$ with $\aleph_0\le\mu\le y\le x$ and $\lambda=w(X)=x\ge\mu$. Fix an injection $u:\lambda\hookrightarrow X$ and a default element $y_0\in Y$; extending maps $\lambda\to Y$ constantly by $y_0$ outside $u[\lambda]$ gives $Y^\lambda\inj Y^X$, while Lemma~\ref{lem:power} gives
\[
A\inj\pw(\mu)\eqp 2^\mu\inj Y^\lambda\inj Y^X.
\]
Hence both $Y^\lambda$ and $Y^X$ are non-WO. Because $\lambda\ge\aleph_0$ and $x,y\ge\aleph_0$, we have $\lambda\sqcup\lambda\eqp\lambda$ and
\[
X\sqcup X\eqp(x\sqcup x)\sqcup\bigl((y\sqcup y)\times A\bigr)\eqp x\sqcup(y\times A)\eqp X.
\]
Currying across disjoint unions therefore gives
\[
(Y^\lambda)^2\eqp Y^{\lambda\sqcup\lambda}\eqp Y^\lambda,\qquad (Y^X)^2\eqp Y^{X\sqcup X}\eqp Y^X.
\]
By Proposition~\ref{prop:squares}, a non-WO set equal to its own square has diagonal record $(w(\cdot),w(\cdot))$ in $\mathcal{D}$. By Lemma~\ref{lem:sep}, $w(Y^X)=w(w(Y)^\lambda)=w(Y^\lambda)$. Thus $Y^X$ and $Y^\lambda$ have the exact same record in $\mathcal{D}$, so $Y^X\eqp Y^\lambda=Y^{w(X)}$ by Theorem~\ref{thm:order}.

For~(2), if $w(X)\le w(Z)$ and $Y\neq\varnothing$, fixing $y_0\in Y$ extends functions $w(X)\to Y$ constantly to $w(Z)\to Y$, so~(1) gives $Y^X\eqp Y^{w(X)}\inj Y^{w(Z)}\eqp Y^Z$. Conversely, if $Y^X\inj Y^Z$ for every nonempty set $Y$, then in particular $b^X\inj b^Z$ and hence $w(b^X)\le w(b^Z)$ for every WO cardinal $b\ge 1$, so Proposition~\ref{prop:aco-compare} yields $w(X)\le w(Z)$. Two-sided antisymmetry gives $(\forall Y\neq\varnothing,\ Y^X\eqp Y^Z)\iff w(X)=w(Z)$, and when $w(X)=w(Z)$ we also have $X=\varnothing\iff w(X)=0\iff w(Z)=0\iff Z=\varnothing$, so $\varnothing^X\eqp\varnothing^Z$ holds as well. (The restriction $Y\neq\varnothing$ in \eqref{eq:compare} cannot be omitted, because $w(\varnothing)=0<1=w(1)$ whereas $\varnothing^\varnothing=1\not\inj 0=\varnothing^1$.)
\end{proof}

\section{Failure of sections and simultaneous basis witnesses}\label{sec:sections}

Although $\PP$ produces a reverse injection for every surjection under $\Ha(A)$, such an injection need not split the surjection, and finite bases do not supply simultaneous witness embeddings across non-WO index sets.

\begin{proposition}[Index sets for Choice and nonsplit self-surjection]\label{prop:choice}
In $\ZF$, assume that $A$ is not well-orderable and satisfies $\Ha(A)$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item For every set $I$, Choice holds for all $I$-indexed families of nonempty sets if and only if $\WO(I)$.
\item There exists a surjection $p:A\twoheadrightarrow A$ such that every fiber $p^{-1}[\{a\}]$ ($a\in A$) is equipotent to $A$ and $p$ admits no section $s:A\to A$ satisfying $p\circ s=\mathrm{id}_A$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), if $\WO(I)$, reindexing $I$ by an ordinal reduces Choice on $I$ to $\ACo$. Conversely, as recorded in OpenAI \cite[Lemma~7.4]{OpenAIPartition2026}, in $\ZF$ the family $\mathcal{E}=\pw(A)\setminus\{\varnothing\}$ admits no selector $c:\mathcal{E}\to A$ with $c(S)\in S$ for all $S\in\mathcal{E}$: indeed, by Foundation $A\notin A$, and defining $f:h(A)\to A\cup\{A\}$ recursively by $f(\xi)=c(A\setminus f[\xi])$ when $A\setminus f[\xi]\neq\varnothing$ and $f(\xi)=A$ otherwise would either inject $h(A)$ into $A$ (if $A\setminus f[\xi]$ never emptied) or stop at a least $\xi<h(A)$ where $f\restriction\xi:\xi\xrightarrow{\sim}A$ well-orders $A$, both impossible.

Apply $\NF(A)$ (Theorem~\ref{thm:main}) to fix a bijection $\psi:\alpha\sqcup(\beta\times A)\xrightarrow{\sim}\mathcal{E}$ with $\alpha,\beta\in\Ord$. On the ordinal summand $\alpha$, $\ACo$ supplies a choice function for $(\psi(0,\xi))_{\xi<\alpha}$. If for every $\eta<\beta$ the $A$-indexed subfamily $(\psi(1,(\eta,a)))_{a\in A}$ admitted a choice function, then the set of such choice functions inside $A^A$ would be nonempty for each $\eta<\beta$; applying $\ACo$ across $\eta<\beta$ would select one choice function per row and combine with the $\alpha$-selector into a selector on $\mathcal{E}$, a contradiction. Hence there exists an $A$-indexed family $(E_a)_{a\in A}$ of nonempty subsets of $A$ with $\prod_{a\in A}E_a=\varnothing$. For any non-WO set $I$, Theorem~\ref{thm:main} provides an injection $e:A\hookrightarrow I$; setting $F_{e(a)}=E_a$ for $a\in A$ and $F_i=\{\varnothing\}$ for $i\in I\setminus e[A]$ produces an $I$-indexed family of nonempty sets with no choice function, completing~(1).

For~(2), using the family $(E_a)_{a\in A}$ above, put
\[
B=\{(a,u,v)\in A^3:u\in E_a\}
\]
and let $\pi_1:B\to A$ be the first-coordinate projection $(a,u,v)\mapsto a$. Because $A\neq\varnothing$ and every $E_a$ is nonempty, $\pi_1$ is surjective onto the non-WO set $A$, so $B$ is not WO. By Theorem~\ref{thm:main}, $A^3\eqp A^2\times A\eqp A\times A\eqp A$, so fix an embedding of $B\subseteq A^3$ into $A$. Its image is non-WO, so $\Min(A)$ gives $B\eqp A$. For each fixed $a\in A$, choosing one element $u_0\in E_a$ embeds $A\hookrightarrow\pi_1^{-1}[\{a\}]=\{a\}\times E_a\times A\subseteq\{a\}\times A^2$ via $v\mapsto(a,u_0,v)$, so $A\inj\pi_1^{-1}[\{a\}]\inj A^2\eqp A$ and hence $\pi_1^{-1}[\{a\}]\eqp A$ by Cantor--Bernstein. Yet any section $\sigma:A\to B$ of $\pi_1$ would write $\sigma(a)=(a,u(a),v(a))$ with $u(a)\in E_a$, producing a choice function $u\in\prod_{a\in A}E_a$, contradiction. Fixing a single bijection $\varphi:A\xrightarrow{\sim}B$ and setting $p=\pi_1\circ\varphi:A\twoheadrightarrow A$ preserves fiber equipotence to $A$ and nonexistence of sections.
\end{proof}

\begin{proposition}[Simultaneous witness assignment in finite bases]\label{prop:assigned-bases}
In $\ZF$, fix an index set $I$, and let $\AC_I$ assert Choice for all $I$-indexed families of nonempty sets. Let $\FB(I)$ assert that every $I$-indexed family $(X_i)_{i\in I}$ admits a finite subset $B\subseteq\{X_i:i\in I\}$ such that $\forall i\in I\,\exists U\in B\,(U\inj X_i)$, and let $\FBwit(I)$ assert that every $(X_i)_{i\in I}$ admits such a finite subset $B\subseteq\{X_i:i\in I\}$ \emph{together with} a function $i\mapsto(U_i,f_i)$ ($i\in I$) satisfying $U_i\in B$ and $f_i:U_i\hookrightarrow X_i$ injective.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item In bare $\ZF$, $\FBwit(I)\iff\FB(I)\land\AC_I$.
\item Under $\Ha(A)$ with $\neg\WO(A)$, $\FBwit(I)$ holds if and only if $\WO(I)$; when $\neg\WO(I)$, simultaneous witness assignment already fails on an $I$-indexed family all of whose members are equipotent to $A$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), assume $\FB(I)\land\AC_I$ and let $(X_i)_{i\in I}$ be given. Choose a finite coinitial subset $B\subseteq\{X_i:i\in I\}$ by $\FB(I)$ (taking $B=\varnothing$ if $I=\varnothing$). For each $i\in I$, the set of witnesses $W_i=\{(U,f):U\in B,\ f\in X_i^U\text{ is injective}\}$ is nonempty, so $\AC_I$ selects $i\mapsto(U_i,f_i)\in W_i$. Conversely, assume $\FBwit(I)$. Clearly $\FB(I)$ holds. Given any $I$-indexed family $(X_i)_{i\in I}$ of nonempty sets (with the empty choice function if $I=\varnothing$), apply $\FBwit(I)$ to obtain a finite $B\subseteq\{X_i:i\in I\}$ and an assignment $i\mapsto(U_i,f_i)$. Because $B$ is finite and every $U\in B$ equals some nonempty $X_i$, finite choice in $\ZF$ picks a function $c_0:B\to\bigcup B$ with $c_0(U)\in U$ for every $U\in B$, and $i\mapsto f_i(c_0(U_i))\in X_i$ is a choice function for $(X_i)_{i\in I}$.

For~(2), the empty basis handles $I=\varnothing$, and Corollary~\ref{cor:fb} proves $\FB(I)$ for every nonempty $I$ under $\Ha(A)$ with $\neg\WO(A)$, so~(1) and Proposition~\ref{prop:choice}(1) give $\FBwit(I)\iff\AC_I\iff\WO(I)$. Explicitly, for any non-WO set $I$, fix an injection $e:A\hookrightarrow I$ (Theorem~\ref{thm:main}) and let $p:A\twoheadrightarrow A$ be the nonsplit surjection of Proposition~\ref{prop:choice}(2). Put $X_{e(a)}=p^{-1}[\{a\}]\eqp A$ for $a\in A$ and $X_i=A$ for $i\in I\setminus e[A]$. Every $X_i$ is equipotent to $A$, yet any finite $B\subseteq\{X_i:i\in I\}$ and witness assignment $i\mapsto(U_i,f_i)$ would combine with a finite-choice selector $c_0$ on $B$ to define $s(a)=f_{e(a)}(c_0(U_{e(a)}))\in p^{-1}[\{a\}]$, a section of $p$, impossible.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

\subsection{Formal verification boundary and inspected external scope}\label{subsec:formal-scope}

We supply no Lean~4 formalization of these internal implications. Mathlib \cite{Mathlib434} defines \texttt{Cardinal} as a quotient of types by equipotence (\path{Mathlib/SetTheory/Cardinal/Defs.lean}, lines~71--83). In \path{Mathlib/SetTheory/Cardinal/Order.lean}, lines~532--541, \path{embeddingToCardinal} uses \path{Classical.choice} and \path{WellOrderingRel} pulls back a well-order along this embedding. Thus interpreting $\neg\WO(A)$ as failure of well-orderability of an ambient Lean type would make the hypothesis impossible. A faithful treatment could use first-order syntax or quantify over structures satisfying $\ZF$, interpreting all sets, ordinals, families and witnesses internally.

We inspected the source of the Lean project accompanying \cite{OpenAIPartition2026}, including \path{lean/docs/244.md}. Paths in the following list are relative to \path{lean/}. The files in \path{ComparatorChallenges/} give comparison statements. The proof modules are separate.
\begin{itemize}[leftmargin=2em]
\raggedright
\item The syntactic target in \path{ComparatorChallenges/PartitionConsistency.lean}, lines~309--320, is \path{OAI.PartitionConsistency.SetLanguage.targetTheory}, namely $\ZF\cup\{\PP,\ACo,\neg\AC\}$. In \path{OAI/SetTheory/PartitionConsistency/Main.lean}, lines~156--184, the theorem \path{OAI.PartitionConsistency.main_consistency} has type $\operatorname{Con}(\ZF)\to\operatorname{Con}(\texttt{targetTheory})$. The proof uses \path{OAI.PartitionConsistency.ConcreteSystem.consistent_target} directly, discarding the implication's premise.
\item In \path{ComparatorChallenges/PartitionPrinciple.lean}, lines~262--273, and \path{OAI/SetTheory/PartitionPrinciple/Models/Separation.lean}, lines~34--48, \path{OAI.PartitionPilot.Forcing.TransitiveGround.exists_model_partitionPrinciple_without_choice} takes an externally countable transitive ground satisfying the listed axioms including Choice, with an internal strongly inaccessible cardinal. It gives a transitive extension containing the ground and satisfying $\ZF+\PP+\neg\AC$. The conclusion does not list $\ACo$. The separate transitive result in \cite[Theorem~1.2]{OpenAIPartition2026} starts from a countable transitive model of $\ZF+\AC$.
\item In \path{OAI/SetTheory/PartitionConsistency/Models/}, the relevant declarations concern a presentation given a forced member, a supported quotient bijection below a strengthening, and a reverse injection below a strengthening from specified slice data. These are \path{OAI.PartitionConsistency.ProductForcing.ordinal_presentation} (\path{OrdinalPresentation.lean}, line~385), \path{OAI.PartitionConsistency.ConcreteSystem.nonwellorderable_quotient_bijection} (\path{ConcreteQuotients.lean}, line~401), and \path{OAI.PartitionConsistency.ConcreteSystem.presentation_reverse_injection} (\path{SliceAssembly.lean}, line~161). Neither headline target states $\exists A\,(\neg\WO(A)\land\Ha(A))$ or \eqref{eq:psi}. We ran no Lean build or kernel replay.
\end{itemize}

\subsection{Deterministic finite controls and their limits}\label{subsec:finite-controls}

The following finite checks used a separate Python~3.12.3 script with the standard library.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item \emph{Presentation slicing (Proposition~\ref{prop:pp}).} The test takes all arrays of $l$ rows of length $s$ over $t$ labels and every binary-valued map on the labels. The triples $(s,l,t)$ are $(2,3,4)$, $(3,3,3)$ and $(3,0,1)$. Restrict to the labels used and take the actual image as codomain. The $223{,}002$ inputs, counting repetitions of the induced maps, give $669{,}000$ slices, of which $285{,}448$ have nonempty fresh target. The script checks retraction onto each nonempty fresh target and assembles the least preimages, which give a section in these finite cases. As a separate control, $f=(0,0,1):3\to2$ has a reverse injection $j=(2,0):2\to3$ with $f\circ j\ne\mathrm{id}_2$.
\item \emph{Finite bases (Corollary~\ref{cor:fb}).} On all $65{,}536$ subsets of $\{0,1,2,3\}^2$, repeatedly removing the upper cone of the lexicographic minimum recovers the componentwise minima in order of decreasing second coordinate. The pair $(0,1),(1,0)$ detects confusion of the two orders.
\item \emph{Powers (Lemma~\ref{lem:sep} and Proposition~\ref{prop:aco-compare}).} Restriction to distinguishing inputs separates each of $66{,}309$ function families for domain and codomain sizes $(0,0)$, $(1,0)$, $(0,2)$, $(3,2)$, $(2,3)$ and $(4,2)$. The first input alone fails to distinguish $(0,0)$ from $(0,1)$. All $36$ cases $0\le n<|X|\le8$ satisfy $2^n<2^{n+1}\le|2^X|$.
\item \emph{Extension intervals and witnesses (Theorem~\ref{thm:gap}, Example~\ref{ex:antichain-sizes}, Proposition~\ref{prop:assigned-bases}).} For $1\le c\le10$ take the two bottom points $(-1,0),(0,0)$ and the integer points $1\le x\le c$, $0\le y\le x$. The test lists all maximal antichains and records their sizes for each nonempty sub-antichain $F$. On this grid the last capacity is $\min(r_m,c-x_m)$, using these integer coordinates. With that change the interval matches all $4{,}092$ marked antichains across the ten grids, with $1{,}438$ maximal antichains. For $2{,}733$ marks the full tail capacity survives. In particular $F=\{(5,3),(9,0)\}$ at $c=9$ gives $\{4,5\}$. Five further orders use $0\le x\le7$ and $y=0$ or $m_0\le y\le x$ for $1\le m_0\le5$, giving $501$ marks. Finally the script tests selector extraction on four disjoint finite intervals of sizes in $\{1,2,3\}$ for all $81$ size vectors, using one smallest interval as basis.
\end{enumerate}

Every finite set is well-orderable. These checks cannot instantiate $\neg\WO(A)$, verify the transfinite arguments or establish consistency of \eqref{eq:psi}.

\raggedright
\bibliographystyle{amsplain}
\bibliography{references}

\end{document}